\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}

\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the seventieth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Hil}{\mathcal H}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\mylink}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\F}{\mathbb F}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\X}{\mathcal X}

\newcommand{\Var}{\operatorname{var}}
\newcommand{\Bbal}{\mathcal B}
\newcommand{\cost}{\operatorname{cost}}

\hypersetup{pdftitle={CGI 70 — When Can Coupled Low-Rank Updates Beat Independent Ones? Exact Trace Costs and Sharp Singular-Value Bounds for Matrix Square Roots}}
\title[CGI 70 --- Optimal low-rank updates of square roots]{CGI 70 --- When Can Coupled Low-Rank Updates\\ Beat Independent Ones? Exact Trace Costs and\\ Sharp Singular-Value Bounds for Matrix Square Roots}
\begin{document}
\begin{abstract}
We determine the least trace norm of a perturbation of rank at most \(r\)
that keeps the \(k\)th singular value of a difference of positive square
roots at least one. If \(k=r(n-1)+p\), with \(1\le p\le r\), the
minimum is \((r-p)d_{n-1}+p d_n\), where \(d_j\) denotes the rank-one
minimum at index \(j\). Every minimizer splits into the indicated
rank-one blocks, with independent choices of sign. Under an operator
norm constraint the sharp bound at index \(rn\) therefore equals the
rank-one bound at \(n\). We prove a more general result for weighted
Cauchy kernels. All optimal matrix weights commute, their scalar
supports have balanced sizes, and any two supports alternate after
deletion of common points. The proof combines separation on a critical
eigenspace with a second variation in two input directions. We obtain strict interlacing for the free nodes and an exact
multiplicity criterion for controllability Gramians.
\end{abstract}
\maketitle

\subsection*{Two adjacent singular values}
Let \(A,B\) be positive semidefinite, with \(\rank(A-B)\le2\)
and \(\norm{A-B}\le1\) in operator norm. Write \(s_j\) for the
\(j\)th largest singular value of \(\sqrt A-\sqrt B\).
Two independent rank-one blocks can attain
\(s_{13}=s_{14}=C_7\), where \(C_7\) is the sharp seventh singular
value for a single rank-one update. Coupling improves only the first
of these two entries.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Index & Two independent blocks & With coupling allowed\\
\midrule
13 & \(0.001266881348\) & \(0.001266881533\) attained\\
14 & \(0.001266881348\) & \(0.001266881348\) maximum\\
\bottomrule
\end{tabular}
\end{center}
Values are rounded to twelve decimal places. The order-13 example
in \cite[Proposition~9.1]{H} improves on \(C_7\) by about
\(0.0000146\%\). The exact maximum at index 13 remains open.
At index 14, Theorem~\ref{thm:op} rules out any improvement in
any dimension.

\subsection*{Three heat modes on the square torus}
At zero phase, a Gaussian integer \(v\) labels a Fourier mode with
decay rate \(|v|^2\) in the units of \cite[Section~1]{H7}.
Select three modes and optimize two control inputs with
\(\norm B_{\rm F}^2\le1\). In the infinite-horizon limit the least
energy for the hardest unit target, starting from zero, is
\(428/9\) for \((1,\mathrm i,2)\) and \(482/9\) for
\((1,2\mathrm i,2)\). Replacing \(\mathrm i\) by \(2\mathrm i\)
raises the optimal worst-case energy by
\(482/428-1\approx12.62\%\). The two triples have the same distinct
rates, \(1\) and \(4\). Their multiplicities differ.
Example~\ref{ex:two} gives the exact calculation for these
three-dimensional systems.

\section{The cost of a singular value}\label{sec:intro}

A rank-two perturbation can produce three singular values of
\(\sqrt A-\sqrt B\) of size at least one. One construction spends the
minimum rank-one cost for two singular values on one block and
one unit on another. No coupling reduces this cost.

Throughout, \(A,B\) are bounded positive semidefinite operators on the
same real or complex Hilbert space. Write \(D=A-B\), \(Y=\sqrt A-\sqrt B\), let
\(\norm{\cdot}\) denote the operator norm, and use
\(\norm{D}_1=\tr|D|\). For finite-rank \(D\), polynomial approximation
on a common spectral interval gives compactness of \(Y\).
Write \(s_k\) for the \(k\)th singular value in decreasing order, with
multiplicities and with zeros appended. Define
\[
 \tau_r(k)=\inf\{\norm D_1:\rank D\le r,\ s_k(Y)\ge1\},
 \qquad d_j=\tau_1(j),\qquad d_0=0.
\]
The optimizations range over all common spaces, with either field
fixed. Matrices of order \(k\) suffice for the extrema at index \(k\). We use
\begin{equation}\label{eq:kp}
 k=r(n-1)+p,\qquad r,n\ge1,\quad 1\le p\le r .
\end{equation}

\begin{thm}[Trace norm]\label{thm:trace}
The infimum is attained, and
\begin{equation}\label{eq:tau}
 \tau_r(k)=(r-p)d_{n-1}+p\,d_n .
\end{equation}
The increments \(d_j-d_{j-1}\) are positive and strictly increasing.
Up to simultaneous unitary equivalence, every minimizing pair is the
direct sum of \(p\) positive rank-one update pairs of order \(n\),
\(r-p\) of order \(n-1\), and a common pair \((C,C)\).
The rank-one blocks are unique up to equivalence and given by \eqref{eq:canonical} below. Omit blocks of order zero. Each nonzero block may be reversed
independently. In the real case the equivalence is orthogonal.
\end{thm}

For the operator norm problem put
\[
 C_{r,n,p}=\sup\{s_k(Y):\rank D\le r,\ \norm D\le1\},
 \qquad C_n=C_{1,n,1}=d_n^{-1/2}.
\]
The last equality follows by homogeneity.
\begin{thm}[Operator norm]\label{thm:op}
The supremum is a maximum, and
\begin{equation}\label{eq:op}
 C_n\le C_{r,n,p}\le
 \left((1-p/r)d_{n-1}+(p/r)d_n\right)^{-1/2}.
\end{equation}
Equality on the right holds exactly for \(p=r\). In particular
\begin{equation}\label{eq:end}
 C_{r,n,r}=C_n\qquad(r,n\ge1).
\end{equation}
All pairs attaining \eqref{eq:end} are obtained from
Theorem~\ref{thm:trace} at \(k=rn\) by dividing both operators by \(d_n\).
Imposing \(A\ge B\) leaves all the optimal values unchanged.
For the trace minimizers and the operator norm maximizers at \(p=r\),
this restriction selects the positive orientation on each nonzero block.
\end{thm}

The distinction between the norms already matters in the first group.
For \(1\le k\le r\), the least trace cost is \(k\), and the least
operator norm cost is one. At higher indices the distinction also
appears within a single group. The rank-two construction in \cite{H}
gives \(C_{2,7,1}>C_7\). Equation~\eqref{eq:end} gives
\(C_{2,7,2}=C_7\).

\subsection*{The role of the kernel}
For a positive update, compression to \(k\) eigenvectors of \(Y\) gives
a Gram matrix with entries
\[
 \frac{2u_i^*u_j}{\sqrt{x_i x_j}(x_i+x_j)},\qquad
 x_i\ge1,\quad u_i\in\F^r .
\]
Here \(\F=\R\) or \(\C\), the nodes \(x_i\) are the selected eigenvalues
and the trace cost is bounded below by \(\sum_i\norm{u_i}^2\).
We first solve a design problem with the more general kernel
\(c(x)c(y)/(x+y)\). The critical eigenspace furnishes a single matrix
function that is contractive at every admissible point. A weighted sum
of covariances then forces all matrix weights to commute. The second
variation rules out two consecutive points of the same support after
common points are removed. This yields both the integer allocation in
\eqref{eq:tau} and a constraint on the locations of the points.
A separate cyclicity argument classifies the possible signs in
Theorem~\ref{thm:trace}.

\subsection*{Related work}
Chen and Belabbas \cite[Theorem~1]{CB} solve a single-input actuator
problem for a fixed positive spectrum by a Cauchy inverse and alternating
signs. We use their scalar mechanism in Lemma~\ref{lem:fixed}.
Section~\ref{sec:gramian} treats a prescribed Gramian eigenvalue with
several inputs and includes a necessary and sufficient condition on
the mode multiplicities. Tr\'elat and Zuazua
\cite[Proposition~2.9]{TZ} characterize the unrestricted covariance
optimum for the smallest Gramian eigenvalue of symmetric systems at
finite horizons. Our multiplicity criterion concerns the infinite
horizon with a fixed number of input columns.
The separating matrix in
Section~\ref{sec:critical} has a counterpart in the equivalence theorem
for \(E\)-optimal design, as in \cite[Theorem~2.1]{DG}. Our eigenvalue
can lie inside the positive spectrum, where the minimum-eigenvalue
concavity argument does not apply directly.
The sign count uses classical oscillation theory for totally positive
matrices \cite[Chapter~5]{Pinkus}.

Shmueli, Drineas and Avron \cite[Theorem~3]{SDA} give relative
singular-value decay estimates for low-rank updates of positive definite
matrix square roots, with a spectral conditioning parameter. Here
the perturbation budget and rank are prescribed, and the spectra
may vary without a fixed positive lower bound. The earlier paper
\cite{H} determines the scalar asymptotic and a finite-order transition
for the operator norm. We recall the scalar optimization to make the
finite-order results independent of that analysis. Only the asymptotic corollary in Section~\ref{sec:op} uses the
rank-one estimate from \cite{H}.

Theorem~1.1 of \cite{H69} compares unrestricted low-rank
approximation with adaptive and fixed rational approximation of
fractional powers. For the square root, the trace cost here gives
an exact finite-index error under a trace budget and a rank bound
on the update. The operator norm problem has the same reduction
to one scalar optimum at the last index of each group.

\section{Weighted Cauchy designs}\label{sec:design}

Let \(\X\) be a nonempty compact subset of \((0,\infty)\) and let
\(c\) be a continuous positive function on \(\X\). In
\(\Hil=L^2(0,\infty;\F)\) set
\[
 w_x(t)=c(x)\ee^{-xt},\qquad
 G(x,y)=w_x^*w_y=\frac{c(x)c(y)}{x+y}.
\]
We regard vectors as columns. An \(r\)-dimensional design assigns
positive semidefinite \(r\times r\) weights \(Q_x\) to finitely many
distinct points of \(\X\). Its information operator and cost are
\begin{equation}\label{eq:design}
 T=\sum_x w_xw_x^*\otimes Q_x,\qquad
 \cost(T)=\sum_x\tr Q_x.
\end{equation}
We also allow positive matrix-valued Borel measures \(Q\) of finite
trace, using the corresponding integrals in \eqref{eq:design}.
The notation for the cost refers to this representation.
The operator \(T\) is positive and compact.
Let \(b_r(k)\) be the least cost subject to
\(\lambda_k(T)\ge1\), with eigenvalues in decreasing order.
Write \(b_j^{\rm sc}=b_1(j)\) and \(b_0^{\rm sc}=0\).
Assume \(n\le|\X|\) in \eqref{eq:kp}, which is exactly the
feasibility condition.

\begin{thm}[Balanced supports]\label{thm:design}
For \eqref{eq:kp} the minimum is
\begin{equation}\label{eq:bd}
 b_r(k)=(r-p)b_{n-1}^{\rm sc}+p\,b_n^{\rm sc}.
\end{equation}
The scalar costs have strictly increasing positive first differences.
Every minimizer is finitely supported. In a common orthonormal basis
of \(\F^r\) all its weights are diagonal. The diagonal measures are
\(p\) scalar minimizers of order \(n\) and \(r-p\) of order \(n-1\),
with the zero measure at order zero. Conversely, every such choice
attains the minimum.

Every scalar minimizer of order \(j\) has exactly \(j\) points.
For any two scalar minimizers of equal or consecutive orders, delete
their common points and label the remaining points by their support.
In decreasing order, consecutive labels differ.
\end{thm}

The last assertion allows ties between distinct optimal supports. It
even applies to a finite set \(\X\) with arbitrary positive weights
\(c(x)\). The full conclusion about finite designs also holds on any
set of positive points, with arbitrary positive \(c\), whenever the
scalar minima at the orders used in the formula are attained. We
explain this extension after the proof.

\subsection{Compactness and reduction to finite designs}
A design can be represented by a positive scalar measure on the
compact set \(\X\times\{u\in\F^r:\norm u=1\}\), with atoms
\((w_x\otimes u)(w_x\otimes u)^*\) and total mass equal to the cost.
Indeed, for \(\mu=\tr Q\) the density \(dQ/d\mu\) is a positive matrix
of trace one almost everywhere. The columns of its positive square
root give such a representation after normalization, with their
squared lengths as weights. Conversely one integrates \(uu^*\) over
the directions at each point. On a bounded mass set, weak convergence
of these scalar measures gives norm convergence of \(T\), by uniform
approximation of the continuous operator-valued integrand by finite
sums of continuous scalar functions times fixed operators. Compactness
of measures with bounded mass therefore gives a minimizer.
Distinct exponentials are linearly independent, which gives feasibility
by scaling a design on \(n\) points with weights \(I_r\).

Given any feasible design, compress its information operator to the
span of \(k\) top eigenvectors. Carath\'eodory's theorem in the real
space of self-adjoint \(k\times k\) matrices represents this compression
by a finite design of the same cost. The new compression is still at
least the identity, so the new design is feasible. If the marginal
measure on \(\X\) has at least \(k+1\) support points, choose \(k+1\)
disjoint compact sets of positive mass in \(\X\). Apply the same
argument to each of their restrictions and to the remaining part,
using the closure of the latter's support. This gives a finite design
with at least \(k+1\) distinct points. Thus proving that every finite
minimizer uses at most \(k\) points will settle the assertion for all
measures.

\subsection{A formula at fixed nodes}
For \(x_1>\dots>x_j\) define
\[
 G_X=[G(x_i,x_\ell)]_{i,\ell=1}^j,\qquad
 \sigma_i=(-1)^{i-1},\qquad
 L_i=\prod_{\ell\ne i}\frac{x_i+x_\ell}{|x_i-x_\ell|}.
\]
Set
\begin{equation}\label{eq:rowsums}
 R_{i\ell}=\frac{4x_i x_\ell L_i L_\ell}
 {c(x_i)c(x_\ell)(x_i+x_\ell)},\qquad
 \mu_i=\sum_\ell R_{i\ell},\qquad F(X)=\sum_i\mu_i .
\end{equation}
\begin{lem}\label{lem:fixed}
On \(j\) prescribed distinct points the unique scalar weights with
minimum cost for \(\lambda_j(T)\ge1\) are the \(\mu_i\) in
\eqref{eq:rowsums}. The cost is \(F(X)=\sigma^*G_X^{-1}\sigma\).
With \(C=\diag(\sqrt{\mu_i})\),
\[
 CG_XC\ge I,\quad \ker(CG_XC-I)=\operatorname{span}\{C\sigma\}.
\]
The function \(g=\sum_i\sigma_i\mu_i w_{x_i}\) satisfies
\(w_{x_i}^*g=\sigma_i\) and \(\norm g^2=F(X)\).
\end{lem}
\begin{proof}
The Cauchy determinant formula applied to cofactors gives
\((G_X^{-1})_{i\ell}=\sigma_i R_{i\ell}\sigma_\ell\).
For positive weights \(a_i\) the Gram inequality is equivalent to
\(\diag(a_i)\ge G_X^{-1}\). Testing on \(\sigma\) gives the lower
bound. At \(a_i=\mu_i\), conjugating the difference by
\(\diag(\sigma)\) gives the form
\(\sum_{i<\ell}R_{i\ell}|z_i-z_\ell|^2\).
It is positive semidefinite with just the constants in its kernel.
At any equality the original difference must kill \(\sigma\), which
determines all the \(a_i\). The remaining identities follow from
\(G_X C^2\sigma=\sigma\).
\end{proof}

\section{Critical directions and scalar supports}\label{sec:critical}

\begin{lem}[Separation]\label{lem:sep}
Let \(T\) be a finite optimal design of cost \(d\) for order \(k\).
There is a positive semidefinite \(W\) supported on \(E=\ker(T-I)\)
with \(\tr W=d\) and
\begin{equation}\label{eq:W}
 (w_x^*\otimes I_r)W(w_x\otimes I_r)\le I_r
 \qquad (x\in\X).
\end{equation}
Here \(w_x\otimes I_r\) maps \(u\) to \(w_x\otimes u\).
\end{lem}
\begin{proof}
Scaling shows that \(\lambda_k(T)=1\).
The compressions to \(E\) of all finite designs \(T'\) of cost \(d\)
form a convex set containing \(I_E\). None is strictly above \(I_E\).
Otherwise compress \((1-s)T+sT'\) to \(E\) plus the space for
eigenvalues of \(T\) above one. After subtracting the identity, the
first block has a positive definite linear term in \(s\), the second
has a positive gap, and the cross terms cost \(O(s^2)\) in the Schur
complement. The compression strictly exceeds the identity for small
positive \(s\). Its dimension is at least \(k\), so scaling down
contradicts optimality.

Separate the convex set from the open translate of the positive
definite cone by \(I_E\). The separating functional is represented by
a nonzero positive semidefinite matrix, since it is bounded below on
that translate. Extend by zero and normalize the trace to \(d\).
Then \(\tr(WT')\le d\) for every such \(T'\). Testing a single
point of mass \(d\) in each unit direction gives \eqref{eq:W}.
\end{proof}

\begin{lem}[Oscillation]\label{lem:osc}
For distinct ordered nodes, a positive diagonal congruence of \(G_X\)
has simple positive eigenvalues. An eigenvector at the \(j\)th largest
eigenvalue has at most \(j-1\) changes of sign after zero entries are
deleted, when chosen real.
\end{lem}
\begin{proof}
Every minor with row and column indices in their original orders is
positive by the Cauchy determinant formula. Each exterior power
therefore has a matrix with positive entries. Its largest eigenvalue,
the product of the corresponding initial eigenvalues, is simple by
Perron's theorem. This gives simplicity at each place. The top
eigenvector of the \(j\)th exterior power has entries of one sign.
Hence the matrix of the first \(j\) eigenvectors has all maximal
minors of one sign. On any \(j+1\) rows the alternating vector of
deleted-row minors is a left null vector. It cannot annihilate a column
combination with strictly alternating entries on those rows.
\end{proof}

\begin{prop}[Saturation and strict interpolation]\label{prop:sat}
A finite optimal scalar design of order \(j>0\) uses exactly \(j\)
nodes. Its cost is \(\min_{|X|=j}F(X)\), and its vector \(g\) from
Lemma~\ref{lem:fixed} satisfies
\begin{equation}\label{eq:strict}
 |w_x^*g|<1\quad(x\in\X\setminus X).
\end{equation}
\end{prop}
\begin{proof}
Let \(T\) be such a design. Its nonzero eigenvalues are those of
a positive diagonal congruence of the Gram matrix on its support.
By Lemma~\ref{lem:osc}, the eigenvalue one is simple. We can take
the separating matrix in Lemma~\ref{lem:sep} to be \(gg^*\) with
\(g\) real. Then \(Tg=g\) and \(|w_x^*g|\le1\) on \(\X\).
Since \(g^*Tg=\norm g^2=\cost(T)\), equality holds at every used point.

Let \(P\) be the spectral projection of \(T\) for \([1,\infty)\).
It has rank \(j\). Suppose there are \(j+1\) contact points, at least
\(j\) of them in the support. On these points choose a nonzero real
vector \((a_i)\) such that
\[
 \Delta=\sum_i a_iw_{x_i}w_{x_i}^*,\qquad P\Delta g=0 .
\]
This imposes at most \(j\) real linear equations. Change the overall
sign if necessary so that a coefficient at the possible unused point
is nonnegative. The identity \(g^*\Delta g=0\) gives \(\sum_i a_i=0\).
Thus \(T+t\Delta\) is a design of the same cost for all sufficiently
small \(t>0\). Independence of the \(w_{x_i}\) and the contact
condition give \(h=\Delta g\ne0\).

Use the space of eigenvectors above one together with \(g+th\).
On this last vector the form of \(T+t\Delta-I\) equals
\[
 t^2 h^*(T+I)h+O(t^3).
\]
The cross terms with the higher space are \(O(t^2)\) because
\(h\perp\ran P\). Its positive gap makes the Schur correction
\(O(t^4)\). The new form is strictly positive on a space of dimension
\(j\), a contradiction after scaling. Consequently there are exactly
\(j\) contacts, all used. Lemma~\ref{lem:fixed} identifies their
weights and \(g\) up to an overall sign.
\end{proof}

In particular the scalar minimization uses only subsets and the
explicit expression \eqref{eq:rowsums}. For \(j\ge2\) deletion of
one point from an optimal \(j\)-set strictly reduces the \(L_i\) at
all remaining points. The discarded diagonal entry is strictly
larger than \(1/G(x_i,x_i)\ge b_1^{\rm sc}\). Hence
\begin{equation}\label{eq:empty}
 b_j^{\rm sc}>b_{j-1}^{\rm sc}+b_1^{\rm sc}.
\end{equation}

\section{Commutativity of all optimal matrix weights}\label{sec:commute}

\begin{prop}\label{prop:commute}
For any finite optimal design in \eqref{eq:design}, all matrices \(Q_x\)
commute.
\end{prop}
\begin{proof}
Use distinct nodes \(z_i\) and write \(Q_i=Q_{z_i}\).
Factor the separating matrix of Lemma~\ref{lem:sep} as \(W=FF^*\)
with finitely many columns and set
\[
 B_i=(w_{z_i}^*\otimes I_r)F,\qquad A_i=Q_i B_i .
\]
Then \(TF=F\) and \eqref{eq:W} give
\begin{equation}\label{eq:BB}
 B_i=\sum_jG(z_i,z_j)A_j,\qquad
 B_iB_i^*\le I_r,\qquad B_iB_i^*Q_i=Q_i .
\end{equation}
Indeed, the nonnegative quantities
\(\tr(Q_i(I_r-B_iB_i^*))\) sum to \(d-\tr(WT)=0\).
The equality of each trace gives the last identity.

Introduce the self-adjoint matrices
\[
 D_i=\begin{pmatrix}0&A_i\\ A_i^*&0\end{pmatrix},\qquad
 L_i'=\begin{pmatrix}0&B_i\\ B_i^*&0\end{pmatrix}.
\]
At a fixed node \(i\) they have a joint eigenbasis with both sets of
eigenvalues in the same increasing order. To see this, take
orthonormal eigenvectors \(a\) of \(Q_i\) with eigenvalues \(\lambda>0\).
The vectors \(b=B_i^*a\) are orthonormal by \eqref{eq:BB}.
The vectors \((a,\pm b)/\sqrt2\) have joint eigenvalues
\((\pm\lambda,\pm1)\). On their orthogonal complement \(D_i\)
vanishes, since \(A_iA_i^*=Q_i^2\), and \(L_i'\) is a
self-adjoint contraction.

For a unit vector \(e\), write \(P_e=I-ee^*\). If the joint eigenvalues
are \((\alpha_l,\beta_l)\) and the squared coordinate moduli of \(e\)
are \(p_l\), then
\begin{equation}\label{eq:covariance}
 (P_eD_ie)^*P_eL_i'e
 =\frac12\sum_{l,h}p_lp_h(\alpha_l-\alpha_h)(\beta_l-\beta_h)\ge0 .
\end{equation}
In particular this scalar is real.

Choose \(e\) to be any unit eigenvector of \(\sum_i c(z_i)D_i\).
Put \(a_i=P_eD_ie\) and \(b_i=P_eL_i'e\). Now
\(\sum_i c(z_i)a_i=0\) and \(b_i=\sum_j G(z_i,z_j)a_j\).
Symmetrization gives
\[
 \sum_i z_i a_i^* b_i
 =\frac12\sum_{i,j}(z_i+z_j)G(z_i,z_j)\Rea(a_i^*a_j)
 =\frac12\left\|\sum_i c(z_i)a_i\right\|^2=0 .
\]
All \(z_i\) are positive, so \eqref{eq:covariance} makes
\(a_i^*b_i=0\) for every \(i\). Summing again without the weights
gives \(\sum_{i,j}G(z_i,z_j)a_i^*a_j=0\).
Strict positive definiteness at the distinct nodes implies \(a_i=0\)
for all \(i\).

Thus any orthonormal eigenbasis of \(\sum_i c(z_i)D_i\) diagonalizes
all the \(D_i\), including in multiple eigenspaces. The upper left
blocks of the commuting block-diagonal matrices \(D_i^2\) are the
\(Q_i^2\). Taking their positive square roots proves the claim.
\end{proof}

In a common basis the design is a direct sum of \(r\) scalar designs.
Assign \(j_l\) eigenvalues at least one to component \(l\), with
\(\sum_l j_l=k\), discarding any excess. Each component costs at
least \(b_{j_l}^{\rm sc}\). Conversely scalar minimizers realize each
such allocation by direct sum. It follows that
\begin{equation}\label{eq:integer}
 b_r(k)=\min_{\substack{j_1+\cdots+j_r=k\\0\le j_l\le|\X|}}
                   \sum_{l=1}^r b_{j_l}^{\rm sc}.
\end{equation}
Equality forces each component to be scalar optimal, including zero
cost for \(j_l=0\). By Proposition~\ref{prop:sat} this uses exactly
\(k\) points counted with their component multiplicities. The
reduction in Section~\ref{sec:design} now excludes every minimizing
measure with more than \(k\) distinct support points.

\section{Mixing two input directions}\label{sec:mix}

Take two nonempty components of an optimal allocation in
\eqref{eq:integer}, of sizes \(m,l\). Keep their nodes fixed, including
both copies of a shared node. Label the two lists \(A,B\) and put
\(s=m+l\). Within each list use decreasing order, with the weights
\(\mu_i\) and signs \(\sigma_i\) of Lemma~\ref{lem:fixed} starting
afresh in each list. Set \(G_{ij}=G(x_i,x_j)\). For a real \(s\times2\)
matrix \(U\) with row vectors \(U_i\) write
\[
 Y(U)_{ij}=G_{ij}U_iU_j^* .
\]
This Gram matrix records the nonzero eigenvalues, with possible extra
zeros, of the design using the two directions. Let \(e_i\) denote the coordinate vector of the list containing
\(i\) and \(e_i'\) the other coordinate vector in \(\R^2\).
Define two matrices by their rows
\[
 U_i=\sqrt{\mu_i}\,e_i^*,\qquad
 V_i=\sigma_i\sqrt{\mu_i}\,e_i^* .
\]
Thus \(D=Y(U)-I_s\ge0\) and \(\ker D=\ran V\) has dimension two.
The matrix \(U\) minimizes \(\norm U_{\rm F}^2\) locally under
\(Y(U)\ge I_s\). Indeed any strict improvement could replace these
two components. Real variations suffice even for the complex problem.

Use the cross variations
\[
 \dot U_i=\sqrt{\mu_i}\,\theta_i(e_i')^*,\qquad
 \dot V_i=\sigma_i\sqrt{\mu_i}\,\phi_i(e_i')^*,\qquad
 \theta,\phi\in\R^s .
\]
Define \(L,Z\) by \(Y(U+t\dot U)-I_s=D+tL+t^2Z\). Only the off-diagonal
blocks of \(L\) can be nonzero, and \(Z\) is block diagonal.
Let \(\mathcal Q(\theta,\phi)\) be the coefficient of \(t^2\) in
\[
 \norm{U+t\dot U}_{\rm F}^2+
 \tr\big((V+t\dot V)^*(I_s-Y(U+t\dot U))(V+t\dot V)\big).
\]
Write \(i_-\) for the number of strictly negative eigenvalues of a
real symmetric form, counted with multiplicity.

\begin{lem}[Upper bound on the negative index]\label{lem:upper}
At a local minimum as above, \(i_-(\mathcal Q)\le s-1\).
\end{lem}
\begin{proof}
Expansion gives
\[
 \mathcal Q=\norm{\dot U}_{\rm F}^2-\tr(V^*ZV)
             -2\tr(\dot V^*LV)-\tr(\dot V^*D\dot V).
\]
Impose \(V^*LV=0\), at most one real linear restriction on \(\theta\)
since the diagonal vanishes. On this subspace the maximum over
\(\dot V\) is attained at \(-D^\dagger LV\), where \(D^\dagger\)
inverts \(D\) on its range and vanishes on its kernel.
This is an allowed cross variation, since \(D\) preserves each list,
\(L\) exchanges the lists and \(LV\) is orthogonal to \(\ker D\).
Two arbitrary kernel components remain, one in the opposite list
for each column. The maximum equals
\begin{equation}\label{eq:maxQ}
 \norm{\dot U}_{\rm F}^2-\tr R,\qquad
 R=V^*(Z-LD^\dagger L)V .
\end{equation}
The matrix \(R\) is diagonal.

Suppose \eqref{eq:maxQ} is negative. Write \(v_j\) for column \(j\)
of \(V\). Multiply the rows of \(U+t\dot U\) in list \(j\) by
\(\sqrt{1+t^2 a_j}\), with
\(
 a_j=(-R_{jj}+\delta)/\norm{v_j}^2
\)
and small \(\delta>0\). Eliminate the positive block on
\((\ker D)^\perp\) from the new Gram matrix minus the identity.
In the kernel basis \(V\) the Schur complement is
\[
 t^2\left(R+\diag(a_j\norm{v_j}^2)\right)+O(t^3)
      =t^2\delta I_2+O(t^3).
\]
Indeed the diagonal rescaling adds
\((A_0Y(U)+Y(U)A_0)/2\) to the quadratic coefficient, where \(A_0\)
is \(a_jI\) on list \(j\), and \(Y(U)V=V\).
The new rows are feasible for small nonzero \(t\). Their cost has
zero linear term and quadratic coefficient
\(\norm{\dot U}_{\rm F}^2-\tr R+2\delta<0\), since the squared norm
of list \(j\) equals \(\norm{v_j}^2\). This contradicts local minimality.

Thus \(\mathcal Q\) is nonnegative on the graph of the linear
maximizer over the restricted \(\theta\)'s, enlarged by both kernel
directions. This subspace has dimension at least \(s-1+2=s+1\)
in \(\R^{2s}\), as claimed.
\end{proof}

\subsection{Two forms with explicit null vectors}
Let \(W_{ij}=\sigma_i\sigma_j\mu_i\mu_jG_{ij}\), let \(W_0\)
retain entries within the same list and let \(W_1=W-W_0\).
Define
\[
 \rho_i=\mu_i^{-1}\sum_j(W_1)_{ij}
        =\sigma_i w_{x_i}^*g_{\rm other},\qquad
 A_1=\diag(\mu_i)-W_0,\qquad B_1=W_1+\diag(\mu_i\rho_i),
\]
where \(g_{\rm other}\) is the interpolating vector of the other list.
By Proposition~\ref{prop:sat}, \(|\rho_i|\le1\), with equality exactly
at shared nodes. Multiplying the rows out gives
\begin{equation}\label{eq:quad}
 \mathcal Q=\theta^*A_1\theta+\phi^*A_1\phi-2\theta^*B_1\phi.
\end{equation}
In detail, a same-list pair contributes
\(-W_{ij}(\theta_i\theta_j+\phi_i\phi_j)\) to the quadratic term of
the negative Gram trace. A cross pair contributes
\(-W_{ij}(\theta_i+\theta_j)(\phi_i+\phi_j)\), summed over ordered
pairs. The remaining terms are \(\sum_i\mu_i(\theta_i^2+\phi_i^2)\).

In coordinates \((\theta+\epsilon\phi)/\sqrt2\) for
\(\epsilon=\pm1\), the two forms are \(A_1-\epsilon B_1\).
Apply a diagonal congruence by \(1/(\sigma_i\mu_i)\) on \(A\)
and \(1/(\epsilon\sigma_i\mu_i)\) on \(B\). This gives
\begin{equation}\label{eq:Hpm}
 H_\epsilon=\diag(\delta_i)-G,\qquad
 \delta_i=\frac{1-\epsilon\rho_i}{\mu_i},\qquad
 i_-(\mathcal Q)=i_-(H_+)+i_-(H_-).
\end{equation}
Here \(G=[G_{ij}]\) includes repetitions. The vector
\begin{equation}\label{eq:q}
 q_i=\begin{cases}
       \sigma_i\mu_i & (i\in A),\\
       -\epsilon\sigma_i\mu_i & (i\in B)
     \end{cases}
\end{equation}
lies in \(\ker H_\epsilon\). This follows by substituting the two
interpolation identities of Lemma~\ref{lem:fixed}.

\section{Interlacing and the integer allocation}\label{sec:signs}

\begin{lem}[Shared nodes]\label{lem:shared}
Assume at least one node belongs to just one list.
For each \(\epsilon\) form a string \(S_\epsilon\) of signs as follows.
Read the nodes in decreasing order. At a point of only one list, use
its sign in \eqref{eq:q}. At a shared point keep the sign once if
the two signs agree. If they disagree, omit the point and reverse
all subsequent signs. Use the cumulative reversals throughout.
If \(b_\epsilon\) points are omitted, then
\begin{equation}\label{eq:lowerindex}
 i_-(H_\epsilon)\ge b_\epsilon+\Var(S_\epsilon),
\end{equation}
where \(\Var\) counts changes between consecutive signs.
\end{lem}

\begin{proof}
Two copies \(i,j\) of the same node have identical rows in \(G\) and
\(\rho_i=\rho_j=\sigma_i\sigma_j\).
If their signs in \eqref{eq:q} agree, both \(\delta_i,\delta_j\)
are positive. For fixed sum of their coordinates, minimize the two
diagonal terms. This replaces their coefficients by
\((\delta_i^{-1}+\delta_j^{-1})^{-1}\) on the sum and separates
one positive direction. The null vector on the sum has the common
sign. When the signs disagree, both coefficients vanish. Keep the sum
with coefficient zero and discard one null direction.

After all mergers the nodes are distinct. The block on the set \(Z\)
of zero coefficients is \(-G_{ZZ}\), negative definite, and contributes
\(b_\epsilon=|Z|\) negative directions. Its elimination leaves
\[
 D_+-\diag(a_i)G_+\diag(a_i),\qquad
 a_i=\prod_{z\in Z}\frac{x_i-z}{x_i+z},
\]
with \(D_+>0\) diagonal and \(G_+\) the original kernel on the
remaining nodes. This follows by successively using
\[
 G(x,y)-\frac{G(x,z)G(z,y)}{G(z,z)}
 = G(x,y)\frac{x-z}{x+z}\frac{y-z}{y+z}.
\]
A diagonal congruence by \(1/a_i\) now gives \(\widetilde D-G_+\)
with \(\widetilde D>0\). The surviving entries of the merged null
vector are multiplied by \(a_i\), so their signs are \(S_\epsilon\).
At least one entry survives. Thus
\(\widetilde D^{-1/2}G_+\widetilde D^{-1/2}\) has eigenvalue one
with this sign pattern. Lemma~\ref{lem:osc} puts at least
\(\Var(S_\epsilon)\) eigenvalues strictly above one.
\end{proof}

\begin{lem}[The combined count]\label{lem:combined}
Let \(h\) be the number of shared nodes. In the ordered list of the
\(u=s-2h>0\) unshared nodes let \(a\) count adjacent pairs with the
same label. Then
\begin{equation}\label{eq:combined}
 \sum_{\epsilon=\pm1}\big(b_\epsilon+\Var(S_\epsilon)\big)=s-1+a .
\end{equation}
\end{lem}
\begin{proof}
Each shared node is omitted for exactly one sign of \(\epsilon\).
Thus \(b_++b_-=h\). To compute the variations, consider two
successive unshared nodes and the \(v\) shared nodes between them.
For \(v>0\) both original list signs alternate together along this
run. One string keeps the entire run and the other omits it.
In the string that keeps it there are \(v+1\) changes between the
two unshared nodes. Each endpoint is consecutive in its own list to
the adjoining shared node. In the string that omits the run, the
\(v\) reversals cancel the effect of the \(v\) advances in each list.
Two equal labels then give one change. Two different labels give none,
since the signs at the first shared point disagree in this string.

For \(v=0\), equal labels give a change in both strings, and distinct
labels give a change in exactly one. In all cases the contribution is
\(v+1\) plus the indicator of equal labels. An initial or final run
of \(v\) shared nodes contributes \(v\) changes, all in its retaining
string. Summing gives \(h+u-1+a\) changes. Adding \(h\) proves
\eqref{eq:combined}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:design}]
For two nonempty components of an optimal allocation, identical
supports already have the same size. Otherwise
Lemmas~\ref{lem:upper}, \ref{lem:shared} and \ref{lem:combined} give
\[
 s-1\ \ge\ i_-(\mathcal Q)\ \ge\ s-1+a .
\]
Hence \(a=0\). The two supports alternate after removing the common
points, so their sizes differ by at most one. By \eqref{eq:empty}
an empty component cannot occur with a component of size at least
two. Thus every optimal allocation in \eqref{eq:integer} is balanced.
This proves \eqref{eq:bd} and the characterization of all minimizers.

For any two scalar minimizers of equal or adjacent orders, their direct
sum is now known to be optimal for two directions. The preceding sign
argument therefore applies to this pair. Finally for \(r=2\), \(k=2j\),
the allocation \((j+1,j-1)\) is strictly suboptimal whenever feasible.
Consequently \(b_{j+1}^{\rm sc}-b_j^{\rm sc}>
b_j^{\rm sc}-b_{j-1}^{\rm sc}\), and \(b_1^{\rm sc}>0\).
\end{proof}

\begin{cor}[Arbitrary node sets]\label{cor:arbitrary}
For finite designs on any \(\X\subset(0,\infty)\) with any positive
\(c\), formula \eqref{eq:bd} holds for infima. When the scalar minima
in that formula are attained, the same description of the minimizing
designs holds. The strict convexity assertion holds at each interior
order for which the adjacent minima are attained.
\end{cor}
\begin{proof}
Restrict to the finite set of nodes of a feasible design. The finite
scalar costs bound the unrestricted infima from above. This proves
the lower bound in \eqref{eq:bd}. Direct sums of scalar approximants
give the reverse bound. At equality the design must be minimizing
on its own support, with each nonempty component attaining its
unrestricted scalar minimum. For strict convexity restrict to the
union of the two adjacent optimal supports. The middle cost on that
union is at least its unrestricted value. The same restriction gives
the interlacing assertion for any pair of attained scalar minima
of equal or adjacent orders.
\end{proof}

\subsection{Strict interlacing at free nodes}
There is further information when the nodes can move. Let
\(A\ne B\) be finite scalar optimal supports of equal or consecutive
orders for the same \(\X,c\). For each support set
\[
 R_A(z)=\sum_{x_i\in A}\frac{\sigma_i\mu_i c(x_i)}{z+x_i},
 \qquad
 T_\epsilon(z)=R_A(z)-\epsilon R_B(z),\quad \epsilon=\pm1 .
\]
For a common point \(x\) let \(\sigma_A(x),\sigma_B(x)\) be its two
signs. Write \(Z\) for the shared points with
\(\sigma_A(x)=\epsilon\sigma_B(x)\).

\begin{lem}\label{lem:simple}
Every point of \(Z\) is a simple zero of \(T_\epsilon\).
\end{lem}
\begin{proof}
Restrict to the union of the supports. Proposition~\ref{prop:sat}
gives \(c(x)R_A(x)=\sigma_A(x)\) on \(A\) and \(|c(x)R_A(x)|<1\)
on the other points, with the analogous statement for \(B\).
List the points in \((A\cup B)\setminus Z\) as \(y_1>\dots>y_d\),
where \(d\ge1\), and put
\[
 B_Z(z)=\prod_{x\in Z}\frac{z-x}{z+x},\qquad
 U(z)=\frac{T_\epsilon(z)}{B_Z(z)}
      =\sum_{i=1}^d\frac{p_i}{z+y_i}.
\]
Indeed the zeros at \(Z\) and the possible poles at \(-Z\) are
removed by division. At each retained point the residue of
\(T_\epsilon\) at \(-y_i\) has the sign of \(T_\epsilon(y_i)\).
This uses strict interpolation at an unshared point and addition of
like signs at a retained common point. Since
\(B_Z(-y_i)=1/B_Z(y_i)\), we have \(p_iU(y_i)>0\).

The polynomial \(U(z)\prod_i(z+y_i)\) has signs \(\sgn p_i\) at
\(y_i\) and \((-1)^{d-i}\sgn p_i\) at \(-y_i\).
For each consecutive pair there is a sign change on exactly one
side. These \(d-1\) open intervals account for the entire degree
bound. In particular the polynomial has no other root.

The signs of \(U(y_i)\) are precisely the string \(S_\epsilon\)
of Lemma~\ref{lem:shared}. A maximal run of points in \(Z\) is a
whole run of shared points, since the two original signs reverse
together along such a run. If bounded on both sides, the run lies
between unshared points of different labels by Theorem~\ref{thm:design}.
As in Lemma~\ref{lem:combined}, the endpoints have the same sign in
the omitting string. There is no positive root in that interval.
An outer run lies beyond the positive intervals already counted.
Thus \(U\) is nonzero on \(Z\), proving simplicity.
\end{proof}

\begin{prop}\label{prop:free}
Two different optimal scalar supports of equal or consecutive
orders cannot share a point interior to \(\X\) at which \(c\) is
differentiable.
\end{prop}
\begin{proof}
At such a common point choose \(\epsilon=\sigma_A(x)\sigma_B(x)\).
On a single support, let \(K=[1/(x_i+x_j)]\),
\(\omega_i=\sigma_i/c(x_i)\) and \(\alpha=K^{-1}\omega\).
Then \(F=\omega^*K^{-1}\omega\) and
\(R_A(z)=\sum_i\alpha_i/(z+x_i)\), with
\(\alpha_i=\sigma_i\mu_i c(x_i)\ne0\).
Differentiation at a free node gives
\[
 0=\partial_{x_i} F
 =2\alpha_i\big((\sigma_i/c)'(x_i)-R_A'(x_i)\big).
\]
The two stationarity equations at \(x\) yield \(T_\epsilon'(x)=0\).
This contradicts Lemma~\ref{lem:simple}.
\end{proof}

\section{An eigenvalue of a controllability Gramian}\label{sec:gramian}

Let \(\Lambda>0\) be a fixed Hermitian matrix of order \(N\), with
distinct eigenvalue set \(\X\) and multiplicities \(m(x)\).
For \(\dot z=-\Lambda z+Bu\), with \(B\in\F^{N\times r}\), consider
the infinite-horizon controllability Gramian
\[
 W_B=\int_0^\infty \ee^{-t\Lambda}BB^*\ee^{-t\Lambda}\dd t .
\]
Use \(c(x)=1\) in Theorem~\ref{thm:design} and define
\(\Bbal=(r-p)b_{n-1}^{\rm sc}+p b_n^{\rm sc}\).
The scalar costs on this finite set are given by
\eqref{eq:rowsums} and a minimum over subsets.

\begin{cor}[Multiplicity criterion]\label{cor:control}
For \(k\le N\) and \(n\le|\X|\),
\begin{equation}\label{eq:gramcontrol}
 \max_{\norm B_{\rm F}^2\le1}\lambda_k(W_B)\le \Bbal^{-1}.
\end{equation}
Equality holds if and only if one can choose the \(p\) optimal
\(n\)-point supports and \(r-p\) optimal \((n-1)\)-point supports
so that each \(x\) occurs at most \(m(x)\) times. Supports may be
repeated. In particular equality holds if \(m(x)\ge r\) at every
point. If \(n>|\X|\), the eigenvalue vanishes for every \(B\).
\end{cor}
\begin{proof}
In an eigenbasis write \(B_x\) for the \(m(x)\) rows of \(B\)
associated to \(x\). The Gramian is the Gram matrix of the vectors
\(w_x\otimes b\) with \(b^*\) a row of \(B_x\). Its positive spectrum
is that of \eqref{eq:design} with \(Q_x=B_x^*B_x\). The cost is
\(\norm B_{\rm F}^2\). A family of positive weights is realizable
exactly when \(\rank Q_x\le m(x)\) for every \(x\), by matrix
factorization. At the unrestricted minimum \(\rank Q_x\) is precisely
the number of supports using \(x\). Homogeneity and the description of
all minimizers prove the assertion. Compactness of the Frobenius ball
gives strict inequality if the condition fails. The rank is at most
\(r|\X|\).
\end{proof}

\begin{prop}[One exceptional multiplicity]\label{prop:capacity}
Suppose every mode has multiplicity \(r\) except one, \(x_0\), of
multiplicity \(1\le m\le r\). At the last eigenvalue the exact cost is
\begin{equation}\label{eq:cap}
 \min_{W_B\ge I_N}\norm B_{\rm F}^2
   =mF(\X)+(r-m)F(\X\setminus\{x_0\}),
 \qquad F(\varnothing)=0.
\end{equation}
All minimizing inputs separate into these scalar designs after unitary
changes of input basis and of basis in each eigenspace.
\end{prop}
\begin{proof}
Every \(B_x\) must have full row rank. Set \(E_x=\ran B_x^*\)
and \(Q_x=B_x^*B_x|_{E_x}>0\). By the polar decompositions of the
\(B_x\), the Gramian is unitarily equivalent on \(\bigoplus_x E_x\)
to \(Q^{1/2}K Q^{1/2}\), where \(Q=\bigoplus_x Q_x\) and \(K\)
is the compression of \(G_X\otimes I_r\) to this space.
Here \(X\) lists all the nodes. All \(E_x\) except possibly
\(E_{x_0}\) are the full input space. Choose an input basis whose
first \(m\) vectors span \(E_{x_0}\). In the resulting order by
input direction, \(K\) is a direct sum of \(m\) full scalar Gram
matrices and \(r-m\) matrices with \(x_0\) removed.
The constraint is \(Q\ge K^{-1}\). Compress to each direction
and apply Lemma~\ref{lem:fixed} to get the lower bound.
Its row sums attain the bound with diagonal \(Q_x\).

At equality \(Q-K^{-1}\) annihilates the alternating test vector
supported on each direction. Between two different directions
\(K^{-1}\) has zero block, while \(Q\) can couple them only at the
same node. Each alternating coordinate is nonzero on its support,
so the corresponding off-diagonal entries of every \(Q_x\) vanish.
This also proves the classification.
\end{proof}

\begin{ex}\label{ex:two}
Take \(\X=\{1,4\}\), \(r=2\), \(k=3\).
The unique one-point optimum uses \(1\), with cost \(2\). In the
order \(1,4\) the two-point Gram matrix and its inverse are
\[
 G_X=\begin{pmatrix}1/2&1/5\\1/5&1/8\end{pmatrix},\qquad
 G_X^{-1}=\frac19\begin{pmatrix}50&-80\\-80&200\end{pmatrix}.
\]
The weights are \(130/9,280/9\). The bound in \eqref{eq:gramcontrol}
is \(9/428\). For \(\Lambda=\diag(1,1,4)\) it is attained by
\[
 B=\frac1{\sqrt{428}}\begin{pmatrix}\sqrt{130}&0\\
                     0&\sqrt{18}\\\sqrt{280}&0\end{pmatrix}.
\]
For \(\Lambda=\diag(1,4,4)\) both supports would require the
single mode at \(1\). By \eqref{eq:cap} the one-point direction must
now use \(4\) in the optimal splitting, at cost \(8\). The exact
maximum drops to \(9/482\).
For the modes listed on the first page, take
\(\Lambda=\diag(1,\rho,4)\), with \(\rho=1\) or \(4\).
In this row order the two optimal designs are
\[
 B_\rho=\frac{1}{\sqrt{410+18\rho}}
 \begin{pmatrix}\sqrt{130}&0\\0&\sqrt{18\rho}\\\sqrt{280}&0\end{pmatrix}.
\]
The entries of the Gramian are
\((B_\rho B_\rho^*)_{ij}/(\Lambda_{ii}+\Lambda_{jj})\).
Its eigenvalues are \(91,9,9\) divided by \(410+18\rho\).
The largest energy over unit targets is the reciprocal of its
smallest eigenvalue, by the minimum-energy formula for the
controllability Gramian.
\end{ex}

\section{Positive square roots}\label{sec:positive}

\subsection{Compression and reconstruction}
First assume \(A-B=UU^*\ge0\) with \(U\) having \(r\) columns,
allowing zero columns. Put
\[
 P=\sqrt A,\qquad Q=\sqrt B,\qquad H=P-Q,\qquad M=(P+Q)/2 .
\]
Operator monotonicity of the square root gives \(H\ge0\). We have
\begin{equation}\label{eq:sylv}
 HM+MH=UU^*,\qquad M\ge H/2 .
\end{equation}
Choose \(k\) orthonormal eigenvectors of \(H\) with eigenvalues
\(x_i\ge1\). Write \(u_i^*\) for the corresponding rows of \(U\).
On the chosen subspace \(M_{ij}=u_i^*u_j/(x_i+x_j)\), so
\begin{equation}\label{eq:gram}
 [G(x_i,x_j)u_i^*u_j]_{i,j=1}^k\ge I_k,\qquad
 \X=[1,\infty),\qquad c(x)=\sqrt{2/x}.
\end{equation}
In fact this is the congruence of \(M\ge H/2\) by
\(\sqrt2\diag(x_i^{-1/2})\).
The corresponding design has cost \(\sum_i\norm{u_i}^2\le\tr D\).
Also \(\norm{\sum_i u_i u_i^*}\le\norm D\).
Conversely, given \eqref{eq:gram}, take
\(H=\diag(x_i)\), \(M_{ij}=u_i^*u_j/(x_i+x_j)\) and form the pair
\[
 A=(M+H/2)^2,\qquad B=(M-H/2)^2 .
\]
Both displayed square roots \(M\pm H/2\) are positive semidefinite,
and \eqref{eq:sylv} gives \(D=UU^*\) with rows \(u_i^*\).
Thus the output is \(H\) and both input costs are the stated
compressed costs. In a bounded operator norm budget \(d\) the diagonal
of \eqref{eq:gram} gives \(1\le x_i^2\le\norm{u_i}^2\le d\).
Closedness, including repeated nodes, now gives attainment of the
minimum operator norm cost for positive updates.

\subsection{The scalar blocks}
For \(j\ge1\) minimize \eqref{eq:rowsums} over
\(h_1>\cdots>h_j\ge1\), using \(c(x)=\sqrt{2/x}\). The expression is
\begin{equation}\label{eq:sqrtF}
 F(h)=\sum_{i,\ell=1}^j
     \frac{2(h_i h_\ell)^{3/2}L_i L_\ell}{h_i+h_\ell}.
\end{equation}
By Lemma~\ref{lem:fixed} and Proposition~\ref{prop:sat}, applied on
each finite node set, this gives the scalar design infimum. Rank-one
self-adjoint updates have a single sign and can be reversed, so
compression and reconstruction identify this infimum with \(d_j\).

For clarity we recall the uniqueness argument from \cite{H}.
The diagonal terms are \(h_i^2 L_i^2\), so bounded sublevels exclude
collisions and bound the largest node. Scaling all nodes by a common
factor scales the cost by its square, hence \(h_j=1\) at the minimum.
In \(t_i=\log h_i\), the logarithm of \(L_i\) is a sum of
\(\log\coth(|t_i-t_\ell|/2)\). Its summands have second derivative
\(\cosh v/\sinh^2 v>0\) in the positive distance \(v\).
Along any direction other than translation each diagonal term is
strictly convex. Along a nonzero translation it is a nonconstant
exponential. In the logarithm of an off-diagonal term the nonlinear
contribution of the pair's own distance is
\(\log\cosh(v/2)-2\log\sinh(v/2)\), which is convex. All remaining
nonlinear terms are convex as well. Thus \(F\) is strictly convex
in the logarithmic coordinates and the minimizing nodes are unique.

Using those nodes and their row sums \(\mu_i\) from \eqref{eq:rowsums},
write
\begin{equation}\label{eq:canonical}
 \begin{aligned}
 H_j&=\diag(h_1,\ldots,h_j),&
 (M_j)_{i\ell}&=\frac{\sqrt{\mu_i\mu_\ell}}{h_i+h_\ell},\\
 A_j&=(M_j+H_j/2)^2,& B_j&=(M_j-H_j/2)^2 .
 \end{aligned}
\end{equation}
The pair \((A_j,B_j)\) realizes trace cost \(d_j\) and output \(H_j\)
with a positive rank-one update. In particular \(d_1=1\).

\begin{cor}[Interlacing of the optimal spectra]\label{cor:nodes}
Write the nodes in \eqref{eq:canonical} as \(h_{j,1}>\cdots>h_{j,j}=1\).
Then
\[
 h_{j+1,i}>h_{j,i}>h_{j+1,i+1}\qquad(1\le i<j).
\]
\end{cor}
\begin{proof}
The two sets share \(1\), and by Proposition~\ref{prop:free} they
share no other point. The remaining nodes alternate with both extremes
in the longer list.
\end{proof}
Here the smallest output eigenvalue in every block is one.
Normalizing the input cost instead rescales the orders differently.

\subsection{All positive minimizers}
Corollary~\ref{cor:arbitrary} and \eqref{eq:gram} give the lower
bound in \eqref{eq:tau} for positive updates, and \eqref{eq:canonical}
gives equality by direct sums. The strict convexity of \(d_j\) also
follows from that corollary.

Suppose now that equality holds. All columns of \(U\) lie in the
selected \(k\)-dimensional subspace, since compression preserves
the trace. In its orthogonal complement a positive eigenvalue of
\(H\) would give a zero diagonal entry of \(M\) by \eqref{eq:sylv},
contrary to \(M\ge H/2\). Since \(H\) is compact and positive it
vanishes there. The cross block of \(M\) is zero by \eqref{eq:sylv},
and the pair is common on that complement.

At each distinct node let \(U_x\) collect the rows with \(x_i=x\).
It has full row rank by \eqref{eq:gram}. The minimizing design has
weights \(U_x^*U_x\), all diagonal in one column basis. The nonzero
columns of \(U_x\) are orthogonal and their number equals the row
dimension. A change of basis inside the \(x\)-eigenspace puts these
columns on coordinate axes, with the lengths dictated by
Lemma~\ref{lem:fixed}. Ordering the rows by input direction makes
\(M\) and \(H\) block diagonal by \eqref{eq:sylv}. These blocks are
exactly \eqref{eq:canonical}. This proves the positive part of
Theorem~\ref{thm:trace}.

\section{Indefinite updates and equality}\label{sec:signed}

Write \(D=D_+-D_-\) for the positive and negative parts and put
\[
 P=(B+D_+)^{1/2}=(A+D_-)^{1/2},\qquad
 H_+=P-\sqrt B,\qquad H_-=P-\sqrt A .
\]
Both \(H_\pm\) are positive and \(Y=H_+-H_-\).
Let \(k_\pm\) count the eigenvalues of \(\pm Y\) at least one.
The min--max principle gives at least \(k_\pm\) eigenvalues at
least one for \(H_\pm\), respectively. The two ranks of \(D_\pm\)
add to \(\rank D\). Their trace costs add to \(\norm D_1\).
Concatenating the two positive allocations and appending unused
directions therefore gives
\[
 \norm D_1\ge b_r(k_++k_-)\ge b_r(k)
 \qquad\text{if }s_k(Y)\ge1 ,
\]
where \(b_r\) refers to the square-root kernel on the half-line.
A branch with zero required count has lower cost bound zero. The last
inequality is strict if \(k_++k_->k\), by the positive scalar increments.
This proves the value of \eqref{eq:tau}. For the operator norm cost,
compress the branches to any required counts summing to \(k\)
and take their positive direct sum. This cannot increase the norm,
since \(\max(\norm{D_+},\norm{D_-})=\norm D\). Thus the minimum
operator norm cost is attained by a positive update as well.

At trace equality \(k_++k_-=k\), each branch is minimizing and
the joint allocation is balanced. A branch of count zero has zero
cost. For the others put \(E_\pm=\ran H_\pm\) and
\(F_\pm=\ker(H_\pm-I)\). By the positive classification, \(E_\pm\)
reduce the same operator \(P\) and have dimensions \(k_\pm\).

The projection of the spectral space of \(Y\) for \([1,\infty)\)
onto \(E_+\) is injective since \(Y\le0\) in quadratic form on
\(E_+^\perp\). By dimensions it is onto. For \(v\in F_+\), take
\(v+z\) in that spectral space with \(z\perp E_+\). Then
\[
 \norm v^2+\norm z^2
 \le (v+z)^*Y(v+z)=\norm v^2-(v+z)^*H_-(v+z).
\]
It follows that \(z=0\) and \(F_+\perp E_-\). We propagate this
orthogonality through each block of the common square root.

\begin{lem}[Cyclicity]\label{lem:cyclic}
Let \(h_1>\cdots>h_j=1\), let \(a_i>0\), and set
\[
 P_0=\diag(h_i/2)+[a_i a_\ell/(h_i+h_\ell)]_{i,\ell=1}^j .
\]
Then the last coordinate vector is cyclic for \(P_0\).
\end{lem}
\begin{proof}
Otherwise there is a nonzero real eigenvector orthogonal to the last
coordinate. Retain only its nonzero coordinates \(v_i\), relabel
their nodes as \(x_1>\cdots>x_s>1\), and relabel the \(a_i\) accordingly.
For its eigenvalue \(\lambda\), the equations give
\[
 R(x)=\sum_i\frac{a_i v_i}{x+x_i},\qquad
 R(1)=0,\qquad R(x_i)=(\lambda-x_i/2)v_i/a_i .
\]
The Cauchy part on these coordinates is positive definite, so
\(\lambda>x_s/2\). The nonzero polynomial
\(q(x)=R(x)\prod_i(x+x_i)\) has degree at most \(s-1\).
If the \(v_i\) change sign \(u\) times, the signs
\((-1)^{s-i}\sgn v_i\) at \(-x_i\) give at least \(s-1-u\) roots
between successive negative nodes. At the positive nodes the factor
\(\lambda-x_i/2\) changes sign at most once, giving at least \(u-1\)
roots between successive positive nodes. The signs at \(-x_s,x_s\)
agree, and the open interval between them contains the root \(1\).
It contributes at least two roots with multiplicities.

If \(q(x_i)=0\) at a positive node, it is the only such node,
\(i<s\), and \(s\ge2\). Assign it a sign consistent with at most
one change of sign in the factor. Adding a sufficiently small
multiple of \(x-1\) of the required sign realizes this assignment
without changing the degree bound, the other node signs or the root
at \(1\). The same count applies to the perturbed polynomial.
In all cases there are at least \(s\) roots, a contradiction.
\end{proof}

In each positive block of \(H_+\) the common \(P\) has precisely
the form in Lemma~\ref{lem:cyclic}, and \(F_+\) contains its last
coordinate vector. Hence \(F_+\) generates \(E_+\) under powers of
\(P\). As \(E_-\) reduces \(P\), we obtain \(E_+\perp E_-\).
On one space the positive blocks have their original orientation,
on the other their orientation is reversed, and on the remaining
space \(A=B\). All these pairs attain the cost by direct calculation.
This completes the proof of Theorem~\ref{thm:trace}.

\section{Operator norm bounds}\label{sec:op}

\begin{proof}[Proof of Theorem~\ref{thm:op}]
At threshold one, \(\norm D\ge\norm D_1/r\) gives the right side of
\eqref{eq:op} by Theorem~\ref{thm:trace} and scaling. For the left side
take \(p\) optimal blocks of order \(n\) and \(r-p\) of order
\(n-1\), omitting empty blocks. Divide both operators by \(d_n\).
The input norm is one and the smallest of the \(k\) singular values
is \(C_n\).
This proves \eqref{eq:end}.

Equality on the right requires a trace minimizer with exactly \(r\)
equal nonzero singular values of \(D\). If \(p<r\) and \(n\ge2\),
the minimizing update has two different nonzero singular values
\(d_{n-1},d_n\). If \(p<r\) and \(n=1\), it has rank \(p\).
Attainment, proved in Section~\ref{sec:signed}, therefore makes the
inequality strict in both cases. When \(p=r\), every trace minimizer
has the required \(r\) equal singular values. Rescaling gives the
stated classification.
\end{proof}

\begin{cor}[A uniform equivalent]\label{cor:uniform}
As \(n\to\infty\), uniformly in all \(r\ge1\) and \(1\le p\le r\),
\begin{align}
 C_{r,n,p}&=4\sqrt2\,n^{-1/4}\ee^{-\pi\sqrt n}
                 \bigl(1+O(n^{-1/2})\bigr),\label{eq:uniform}\\
 0\le \frac{C_{r,n,p}}{C_n}-1
 &\le(1-p/r)\left(\frac{\pi}{2\sqrt n}+O(n^{-3/4})\right).
 \label{eq:gain}
\end{align}
\end{cor}
\begin{proof}
We use the rank-one estimate \(C_n=4\sqrt2\,n^{-1/4}\ee^{-\pi\sqrt n}
(1+O(n^{-1/2}))\) from \cite{H}. By \eqref{eq:op} the quantity in
\eqref{eq:uniform} lies between \(C_n\) and \(C_{n-1}\) for \(n\ge2\).
For the second assertion set \(h=\lfloor n^{1/4}\rfloor\).
Strict convexity implies
\[
 \frac{d_n-d_{n-h}}h\le d_n-d_{n-1}
                 \le\frac{d_{n+h}-d_n}h .
\]
The estimate
\(\log d_n=2\pi\sqrt n+\frac12\log n-\log32+O(n^{-1/2})\)
gives \(d_{n\pm h}/d_n=1\pm\pi h/\sqrt n+O(n^{-1/2})\).
Therefore \((d_n-d_{n-1})/d_n=\pi/\sqrt n+O(n^{-3/4})\).
Expanding the right side of \eqref{eq:op} after division by \(C_n\)
gives \eqref{eq:gain}, since \(0\le1-p/r\le1\).
\end{proof}

The inequality in \eqref{eq:gain} bounds the possible improvement
over the scalar value. The exact operator norm maxima for intermediate
indices in general, and the sharp size of their improvement, remain
open.

\subsection*{Adding two labels to a divisor frame}
For the divisor sums in \cite[Section~1]{H33}, set the phase parameter
to zero. Every normalized sum then equals one. Use the four columns
\((1,a,a^2,a^3)\) at \(a=(j-20)/20\) for each integer label \(j\).
Let \(N\) contain the rows for \(4,25,10,39,6,15\), and append
the two rows \(U\) for \(9,16\) to obtain \(N_+\).
Write \(G=N^*N\) and \(H=N_+^*N_+\).
As in the one-row calculation of \cite[Section~12]{H69}, the matrix
needed to update the orthonormal frame is
\(Y=G^{-1/2}-H^{-1/2}\). Here
\[
 D=G^{-1}-H^{-1}=G^{-1}U^*(I+UG^{-1}U^*)^{-1}UG^{-1}
\]
is positive semidefinite of rank two. Its trace \(b\) is about \(3.46347674\).
Theorem~\ref{thm:trace} and homogeneity give
\[
 s_3(Y)\le\sqrt{\frac{b}{1+d_2}}<0.2368537,\qquad
 s_4(Y)\le\sqrt{\frac{b}{2d_2}}<0.1688540 ,
\]
using \(d_1=1\) and \(d_2=C_2^{-2}\) from \cite{H}.
These bounds control the best rank-two and rank-three errors in
operator norm. Direct numerical evaluation gives approximately
\(0.03023136\) and \(0.00102481\), respectively. For a correction
\(L\), the approximate frame \(N_+(G^{-1/2}-L)\) differs from
\(N_+H^{-1/2}\) by at most \(\norm{N_+}\norm{Y-L}\).
All values here refer to the stated affine coordinate.

\subsection*{Verification files}
The directory \texttt{anc/} contains the instructions in
\texttt{README.txt}, six exact checks and their reference data.
The scripts \texttt{check\_rank.py} and \texttt{cgi\_examples.py}
verify the rank-two witness, the scalar bounds and the calculations
for the heat modes and the divisor frame. The logs are
\texttt{replay.txt}, \texttt{check\_rank.txt} and
\texttt{cgi\_examples.txt}. The extremal statements follow from
the proofs above.

\clearpage
\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected its scope for the Complex Geometry of Integers series. He chose to present the comparison at indices 13 and 14 alongside the Gaussian integer example and requested the connections to earlier papers and the inclusion of verification programs and logs.

OpenAI's ChatGPT and Codex assisted with the mathematical development, including the commutativity argument, the second variation, the extension to weighted Cauchy designs, the interlacing proof and the Gramian application. They also assisted with the examples, literature search, proof review, verification software and manuscript preparation. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}